\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1.02in,top=.98in,bottom=.95in,headheight=16pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={The Grothendieck–André period conjecture for arbitrary 1-motives},
pdfauthor={Christopher D. Long; Antoine-Auguste Le Blanc},
pdfkeywords={Grothendieck–André period conjecture, 1-motives, algebraic independence, periods, Mumford–Tate groups, elliptic integrals},
pdfsubject={A deduction from finite-precision comparison}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{green}#1}\enspace}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\G}{\mathbb G}
\newcommand{\PP}{\mathbb P}\newcommand{\OO}{\mathcal O}
\newcommand{\T}{\mathcal T}\newcommand{\LL}{\mathcal L}
\newcommand{\D}{\mathcal D}
\newcommand{\frg}{\mathfrak g}\newcommand{\frh}{\mathfrak h}
\newcommand{\frmm}{\mathfrak m}\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\ttg}[1]{\langle #1\rangle^{\otimes}}

\newcommand{\dR}{\mathrm{dR}}
\newcommand{\OAI}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1}
\newcommand{\ZP}{\OAI/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026}
\newcommand{\leanurl}{\OAI/lean/OAI/NumberTheory/Transcendence}
\newcommand{\mturl}{\OAI/preprints/The-Mumford-Tate-conjecture-for-abelian-varieties-December-11-2026}
\newcommand{\orbiturl}{\OAI/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026}
\newcommand{\schurl}{\OAI/preprints/Schanuels-conjecture-December-11-2026}
\newcommand{\hmsurl}{https://home.mathematik.uni-freiburg.de/arithgeom/preprints/buch-errata}
\DeclareMathOperator{\trdeg}{trdeg}\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Lie}{Lie}\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Isom}{Isom}\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Alb}{Alb}\DeclareMathOperator{\Div}{Div}
\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.35em,parsep=0pt}
\title{\vspace{-1.6em}\bfseries\color{ink}The Grothendieck–André period conjecture\\[2pt]for arbitrary 1-motives}
\author{Christopher D. Long \and Antoine-Auguste Le Blanc\thanks{Le Blanc cryptographic author identifier\newline
\texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Assuming Theorem 7.6(ii) of OpenAI's preprint on effective
Zilber–Pink for mixed Shimura varieties, we prove the
Grothendieck–André period conjecture for arbitrary Deligne
1-motives over any subfield $K$ of $\mathbb C$. For each object
in the rational Tannakian category they generate, adjoining the
entries of its period matrix to $K$ gives a field of transcendence
degree over $\mathbb Q$ at least the dimension of its motivic Galois
group. If $K$ is algebraic over $\mathbb Q$, we obtain equality and
the comparison point is Zariski generic in the period torsor.
The proof passes from finite-precision comparison to a pointwise
Lie algebra inclusion and descends along maps of period torsors.
Over algebraic fields we give a second proof using OpenAI's period
orbit bound and its Mumford–Tate theorem for 1-motives. We also
compute two relative transcendence degrees in terms of the
unipotent radical and its commutator subgroup, and exhibit an
infinite family of algebraically independent real elliptic integrals.
\end{abstract}

\noindent A Deligne $1$-motive $[L\to G]$ consists of a lattice mapping
to an extension of an abelian variety by a torus. We work up to
isogeny. Let $K\subseteq\C$ be any subfield, with the displayed
embedding. In rational Nori motives let $\mathcal C_1(K)$ be the full
Tannakian subcategory generated by these $1$-motives. It includes
their duals, tensor products and subquotients.

For $M\in\mathcal C_1(K)$, let $P_M$ be the Betti-to-de~Rham
comparison matrix in rational Betti and $K$-de~Rham bases. Write
$\ttg{M}$ for the Tannakian category generated by $M$, $G_K(M)$ for
its group with respect to the Betti fiber functor, and $\MT(M)$ for the
Mumford--Tate group of the rational mixed Hodge structure.

\begin{theorem}\label{thm:main}
Assume the instance of OpenAI's Theorem~7.6(ii) specified below.
For every $K\subseteq\C$ and every $M\in\mathcal C_1(K)$,
\[
 \boxed{\displaystyle
 \trdeg_{\Q}K(P_M)\ \ge\ \dim G_K(M)\ =\ \dim\MT(M).}
\]
If $K/\Q$ is algebraic, equality holds throughout and the
comparison point is Zariski generic over $K$ in the period torsor of $M$.
\end{theorem}

\noindent This proves, under the stated hypothesis, the
generalized period conjecture of Andr\'e \cite[letter, p.~26]{Letter},
also called the Grothendieck--Andr\'e period conjecture
\cite[Conjecture~0.3]{Bertolin}, \cite[Conjecture~1.2]{BPSS}
for the entire subcategory $\mathcal C_1(K)$. The field of definition
counts in the transcendence degree. There is no restriction on the
abelian dimension, the extension class or the points defining $M$.

\newpage
\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
\lead{Why the field of definition matters.}
For an elliptic curve with transcendental $j$-invariant the bound
counts $j$ together with the periods. Even the Tate motive rules
out a general bound over $K$ itself. Taking $K=\ol{\Q(2\pi i)}$,
its period $2\pi i$ adds nothing to $K$, although its group has
dimension one. The field $K(P_M)$ is unchanged by either change of
bases or by replacing the matrix with its inverse or inverse transpose.

\lead{Related results.}
Bertolin \cite[Corollaire~1.3]{B02} relates the case with no
abelian part to Schanuel's conjecture. Bertolin--Waldschmidt
\cite[Theorem~4.3]{BW} and Bertolin \cite[Theorem~0.4]{Bertolin}
formulate elliptic versions in the split and nonsplit cases.
For dimension formulas in these settings see
\cite{Bdim,BP}. Huber--W\"ustholz \cite[Theorem~9.10]{HW}
describe the linear relations between $1$-periods over
$\ol{\Q}$. In the present problem the relations can be polynomial
of arbitrary degree. Bakker--Tsimerman \cite[Theorem~1.1]{BT}
prove a functional analogue over a field of meromorphic functions
with a relative motivic group.

OpenAI \cite[\S6.1]{OMT} derives the period equality for abelian
varieties over number fields. Its Lean release \cite{Lean} goes
further. The statement \texttt{IndividualPeriods} includes genericity
and the transcendence-degree equality with the Mumford--Tate
dimension for systems generated by $1$-motives over $\ol{\Q}$.
Section~\ref{sub:fixed} gives a deduction of the algebraic-base case
from two written results of OpenAI. Our main concern is the lower
bound when the field of definition contains transcendental elements.

Goel
\cite[Theorem~1.1]{Goel} treats mixed Tate motives over number fields, a
different category which includes extensions in higher Tate degrees.
We use no result about such extensions.

\lead{The comparison input.}
For the general case we use the written finite-precision comparison
theorem \cite[Theorem~7.6(ii)]{O}, in the ordinary ultrapower regime
of \cite[\S\S7.1, 7.4--7.6]{O}, at $g=0$ with an interior marking
and no auxiliary coordinates. It suffices to take a finite sum of
the surface systems $H^2(Y_s,\Q)(1)$ in \S\ref{sec:family}
and a Tate line. We need both the representative on the actual
comparison graph and the submersion on its algebraic residue locus.
Section~\ref{sec:point} supplies the full passage to the original
point, following our \cite[Proposition~2.1]{LL}. For a related
formulation in terms of field differentials, see
\texttt{DifferentialConclusions} in \cite{Lean}. We do not assume
that formulation.

\lead{Method.}
The only data that vary are smooth affine surfaces. At the chosen
fiber their cohomology realizes duals of curve $1$-motives. The dimension of a fiber of
the map of period torsors bounds the loss of transcendence degree
upon passing to a subquotient. Section~\ref{sec:alternate}
gives another proof of descent, by derivations.

\lead{Relative periods.}
As in \cite[Theorem~1.1]{Relative}, we ask which periods remain
independent after adjoining other periods. Theorem~\ref{thm:central}
identifies the contributions of the unipotent radical and its
commutator subgroup. Corollary~\ref{cor:integral} gives an explicit
family of real elliptic integrals. For instance,
\[
 \int_3^\infty\frac{dx}{(x-2)\sqrt{x^3-x+1}}
       =0.23822438580500811728\ldots
\]
is then transcendental over the field generated by all periods
of $1$-motives over $\ol{\Q}$ with at most two nonzero weight grades.
\newpage
\section{Two reductions by Tannakian duality}\label{sec:torsor}

Put $k=\ol{\Q}\subset\C$. If $\trdeg_{\Q}K$ is infinite, the lower bound
is automatic. We work with finite transcendence degree in numerical
subtractions. All groups attached to a single object are of finite type.

\begin{lemma}[Descent along a period torsor]\label{lem:torsor}
Let $M\in\ttg{V}$ over $K$. Then $K(P_M)\subseteq K(P_V)$ and
\begin{equation}\label{eq:fiberbound}
 \trdeg_{K(P_M)}K(P_V)
 \le \dim G_K(V)-\dim G_K(M).
\end{equation}
Consequently, the numerical lower bound for $V$ implies the bound for $M$.
For each object $U$, $\trdeg_K K(P_U)\le\dim G_K(U)$.
\end{lemma}
\begin{proof}
On $\ttg{U}$, Betti and de~Rham realization give fiber functors with a
tensor comparison over $\C$ \cite[\S\S9--10, 13.1]{HMS}. The scheme
\[
 T_U=\Isom^\otimes_{\ttg{U}}(\omega_B\otimes_{\Q}K,\omega_{\dR})
\]
is a $G_K(U)_K$-torsor \cite[Theorems~2.11 and 3.2]{DM}. Evaluation
on $U$ is a closed immersion into the scheme of invertible matrices.
Indeed, after extension to $\C$, the comparison trivializes the torsor
and evaluation becomes a translate of the faithful representation on
the tensor generator \cite[Propositions~2.20--2.21]{DM}.
Closed immersions descend by faithful flatness. The field of the
comparison point is thus exactly $K(P_U)$, since the determinant
inverse adds nothing. This gives the individual upper bound.

Restriction $T_V\to T_M$ is defined over $K$ and sends comparison to
comparison, proving the field inclusion. The group morphism
$G_K(V)\to G_K(M)$ is faithfully flat by \cite[Proposition~2.21(a)]{DM},
since $\ttg{M}$ is a full tensor subcategory closed under subobjects.
Take the fiber over the $K(P_M)$-valued comparison point. After
extension to $\C$ and translation by the actual comparison of $V$ it
is the kernel of that group morphism. Its dimension is the difference
on the right of \eqref{eq:fiberbound}. The point with matrix $P_V$
lies in this fiber, proving the inequality. Apply additivity of
transcendence degree in the tower.
\end{proof}

\begin{lemma}[Algebraic base change]\label{lem:base}
For $M\in\mathcal C_1(K)$ and $\ol K$ the algebraic closure inside $\C$,
\[
 G_K(M)^\circ=G_{\ol K}(M_{\ol K})=\MT(M)
\]
as groups on the common rational Betti space. The absolute
transcendence degree is unchanged by this base change.
\end{lemma}
\begin{proof}
For rational Nori motives use the Galois exact sequence
\cite[Theorem~9.1.16 and corrected \S9.5]{HMS}, \cite[Theorem~5.10,
\S10]{Kahn}. In the image on $M$ the geometric subgroup is normal
with finite quotient, since a finite-type quotient of the profinite
Galois group factors through a finite quotient. Over $\ol K$,
Andr\'e's Theorem~1.2.1 \cite{Andre} identifies this subgroup with the
connected Mumford--Tate group. The Betti space stays fixed, and a
$K$-de~Rham basis extends to $\ol K$. The field extension
$\ol K(P_M)/K(P_M)$ is algebraic.
\end{proof}
\newpage
\subsection{Connected components and the period point}\label{sub:artin}

The distinction between $K$ and $\ol K$ affects the components of
the group. We record its effect on the torsor. This also explains why
the transcendence-degree equality suffices for the original period
conjecture over \emph{every} algebraic field.

\begin{lemma}\label{lem:integral}
For $M\in\mathcal C_1(K)$ let $G=G_K(M)$. There is a finite Galois
extension $L/K$ inside $\C$ with group $G/G^\circ$, viewed as a
constant finite group. The period torsor $T_M$ has a natural map
to $\operatorname{Spec} L$ under which it is geometrically integral
over $L$. In particular $T_M$ is an integral $K$-scheme.
\end{lemma}
\begin{proof}
By the exact sequence in Lemma~\ref{lem:base}, the composite map from
the full motivic Galois group over $K$ onto $G/G^\circ$ factors
through the profinite group scheme $\operatorname{Gal}(\ol K/K)$.
The map factors through a constant finite quotient, so its image
is constant and equals the Galois group of some $L/K$. The regular permutation representation
of this finite group, pulled back to $G$, gives an object $A$ of
$\ttg{M}$. On the full motivic group this is the representation
corresponding to the Artin motive
\[
                         A=H^0(\operatorname{Spec} L,\Q)
\]
by the description of the Galois quotient in
\cite[\S\S9.4--9.5]{HMS}. Its group is the whole quotient, by
faithfulness of the regular representation.

The torsor $T_A$ is finite \'etale over $K$ of degree $[L:K]$.
Its de~Rham-to-Betti comparison in a $K$-basis $(e_j)$ of $L$
and the basis indexed by the embeddings of $L$ over $K$ has matrix
\[
             \big(\tau(e_j)\big)_{\tau,j},
             \qquad \tau:L\hookrightarrow\C,\quad \tau|_K=1_K
\]
as in \cite[\S13.3]{HMS}. Its entries generate $L$ over $K$ by
normality and the identity embedding. The inverse matrix has the
same field. Thus the comparison point of $T_A$ has residue field
$L$, accounting for its entire degree, and $T_A=\operatorname{Spec} L$.

Restriction $T_M\to T_A$ is a torsor under $G^\circ$ after base
change of the group to $L$. Indeed, after extension via $L\subset\C$,
the actual comparison identifies the fiber with $G^\circ_\C$.
A connected algebraic group in characteristic zero over an
algebraically closed field is integral. This gives the assertion.
\end{proof}

\noindent Thus even when $T_M$ splits into several components after
extension to $\C$, a complex comparison point of transcendence
degree $\dim G$ over $K$ is generic over $K$. For example, $H^0(\operatorname{Spec}\Q(\sqrt2),\Q)$ over $\Q$
has a torsor consisting of one closed point of degree two. Its
base change to $\C$ consists of two points.

\lead{Relation to Grothendieck's original conjecture.}
For $K=\Q$, Theorem~\ref{thm:main} gives precisely
\cite[Conjecture~21]{Ayoub} on $\mathcal C_1(\Q)$.
In Ayoub's pairing~(8), the comparison goes from de~Rham to Betti.
Its entries generate the same field as $P_M$. More generally, for
$M\ne0$ this pairing generates $K(P_M)$ over $\Q$. Indeed, the
ratio of a nonzero pairing multiplied by any $a\in K$ to the
original pairing recovers $a$, by scaling the de~Rham vector.
Thus the assertion for general $K$ gives the inequality in
\cite[Remark~24]{Ayoub} on $\mathcal C_1(K)$. The zero object is
immediate. Both formulations in \cite{Ayoub} range over all mixed
motives. We use the identification with the Mumford--Tate group
in Lemma~\ref{lem:base} only in the category generated by $1$-motives.
\newpage
\section{Generators at a single fiber}\label{sec:curves}

From now until the final base change, $K$ is algebraically closed. For
a smooth connected affine curve $C/K$ and a finite reduced $D\subset C$
(possibly empty) put
\[
 A(C,D)=[\Div_D^0(C)\longrightarrow\Alb^0(C)].
\]
The divisor map is induced by the Albanese map. Write $U^*$ for the
\emph{tensor dual} of a motive or realization.
Ayoub--Barbieri-Viale \cite[\S4.3, Lemma~5.7 and Corollary~5.9]{AB}
identify the mixed realization of $A(C,D)$ with $H_1(C,D;\Q)$, including
the de~Rham comparison over $K$. Therefore $A(C,D)^*$ realizes
$H^1(C,D;\Q)$.

\begin{lemma}\label{lem:gen}
Each $M\in\mathcal C_1(K)$ belongs to $\ttg{V}$ for a finite sum
\[
 V=\Q(1)\ \oplus\ \bigoplus_{i=1}^{a} A(C_i,D_i)^* .
\]
\end{lemma}
\begin{proof}
It suffices to treat one Deligne $1$-motive, since generation uses only
finitely many operations on finitely many objects. Use the curve-pair
diagram of \cite[\S\S1.2--1.4, 4.1, Theorem~4.5]{AB} with rational
coefficients. The object comes from a finite subdiagram with spaces
$V_i=H_1(C_i,D_i;\Q)$ and endomorphism algebra
$R\subset\prod_i\End_{\Q}(V_i)$. It is represented by a finite left
$R$-module. Choosing rational bases gives a left-linear injection
\[
 R\ \lhook\joinrel\longrightarrow\ \bigoplus_i V_i^{\dim V_i},
 \qquad b\longmapsto \big(b_i e_{ij}\big)_{i,j}.
\]
Every finite module is a quotient of finitely many copies of the left
regular module. This gives a subquotient of a finite sum of diagram
objects. The functors to the filtered diagram category, to $1$-motives
and to rational Nori motives are exact. Components of curves can be
separated, and a zero-dimensional component contributes no $H_1$.
Taking duals is allowed in the generated tensor category.
\end{proof}

The following construction is the curve case of the suspension in
\cite[proof of Lemma~8.1]{Orbit}, where the general argument gives
an injection. Here the dimensions of the curve and the marked set
give an isomorphism. For affine hypersurfaces compare
\cite[Lemma~4.1 and Proposition~4.1]{KZ}.

\begin{lemma}[Realization by a surface]\label{lem:surface}
Put $\LL=\OO_C(D)$ and let $s$ be its canonical section. In the total
space of $\OO_C\oplus\LL$ let $Y$ be defined by $uv=s$, with $u$
scalar and $v$ in $\LL$. Then $Y$ is a smooth affine surface and
\[
 H^2(Y,\Q)(1)\simeq H^1(C,D;\Q)
\]
in Betti mixed Hodge and $K$-de~Rham realizations with comparison.
\end{lemma}
\begin{proof}
Affineness follows from that of $C$. At $u=v=0$ smoothness follows
from simple vanishing of $s$. Elsewhere it is immediate. Write
$A=(v=0)$ and $B=(u=0)$ in $Y$. These are unions of affine lines,
one line per point of $D$ on each side. They meet transversely at the
origins. The forgetful map $H^2(Y,A)\to H^2(Y)$ is an isomorphism,
since $H^1(A)=H^2(A)=0$.

Restriction to $Y\setminus B$ gives an isomorphism on relative
cohomology. Indeed, in the diagram for the pair the map on supported
cohomology $H^j_B(Y)\to H^j_{A\cap B}(A)$ becomes
$H^{j-2}(B)\to H^{j-2}(A\cap B)$ by the Thom isomorphism.
It is an isomorphism, since each line retracts to its origin.
Transversality identifies the complex normal lines, hence the two Thom
classes under restriction \cite[Proposition~2.1.9]{HMS}. The localization
sequence for the mapping cone of the pair proves the claim.

On $u\ne0$, the coordinates $(u,c)$ give the pair
$\G_m\times(C,D)$. The exterior product induces
\[
 H^1(\G_m)\otimes H^1(C,D)
 \xrightarrow{\ \sim\ } H^2(Y\setminus B,A\setminus B).
\]
Indeed $H^2(C,D)=0$ by affineness and finiteness of $D$, and
$H^2(\G_m)=0$. Here $H^1(\G_m)=\Q(-1)$. All arrows used for the
isomorphisms are forgetful, restriction or exterior product maps of
algebraic pairs over $K$. Thus they are maps of mixed realizations
\cite[\S\S6.3, 10.1]{HMS}. It suffices to check invertibility on Betti
spaces by comparison and strictness. In particular the topological
Thom argument requires no choice of a de~Rham splitting.
\end{proof}

\section{Verification of the geometric input}\label{sec:family}

Take finitely many pairs as in Lemma~\ref{lem:gen}. Include smooth
projective completions $\ol C_i$ and order all marked and missing points.
Choose a finitely generated field $F/k$ in $K$ over which these data
are defined. Let $S/k$ be a smooth integral affine model of $F$. The
embedding $F\hookrightarrow K$ gives $x\in S(K)$ generic over $k$.
We can shrink over $k$ so that the completed curves are smooth and
projective with disjoint marked and boundary sections, and the open
curves are affine over $S$. For the last assertion one may spread
affine equations and the generic-fiber isomorphism. Genericity retains
$x$ through each such shrinking.

\lead{Compactification.}
The preceding formula for $Y$ works relatively. An explicit smooth
projective compactification over $S$ is the blow-up
\[
 \ol Y=\operatorname{Bl}_{D\times\{0\}}
             (\ol C\times_S\PP^1_S).
\]
Remove the strict transforms of $u=0$, $u=\infty$ and the fibers over
the missing sections of $\ol C$. Locally the ideal is $(u,s)$, and the
remaining chart with $u$ as generator has $v=s/u$. Under change of
trivialization these coordinates transform as sections of $\LL$. The
centers are disjoint sections in a smooth relative surface. The two
horizontal boundary components are disjoint, as are the missing fibers.
Their only crossings are transverse, away from the centers. The boundary
is relative simple normal crossings, including when $D$ is empty.

\lead{The three realizations.}
The compactification verifies the hypothesis of
\cite[Proposition~10.1]{O} for the unit anchor.
Here is the special case needed. For each $f:Y\to S$, use $R^2f_*\Q(1)$ with its integral lattice modulo
torsion. The smooth proper compactified pair is locally topologically
trivial, by lifting base vector fields tangent to the boundary strata
and using properness. The cohomology sheaves are local systems with
the specified fibers. The algebraic mixed Hodge module direct image,
with the usual dimension shift, gives the admissible variation with
polarizable weight gradeds and quasi-unipotent local monodromy
\cite[Theorem~3.27, following remark and \S4]{Saito}.

The relative logarithmic de~Rham complex of the compactified pair,
filtered by degree, gives algebraic bundles and Hodge filtration over
$k$ after shrinking by coherent base change
\cite[\S3, Theorem~3.2.5]{DH}. The Gauss--Manin connection is algebraic
and integrable \cite[Theorem~1]{KO}, regular singular and horizontal for
comparison \cite[II, 6.13--6.14, 7.7, 7.9]{DE}.
The finite data of the families descend to a number field. After
shrinking, the corresponding $2$-adic cohomology is lisse with the
geometric Betti comparison. For the constructible direct
images use comparison at finite levels, then take the inverse
limit and invert $2$
\cite[Expos\'e~XVI, 1.1, 1.5, 4.1(ii), 5.1]{SGA4}.
The limit of the universal coefficient torsion terms from the next
degree vanishes since their transition is multiplication by $2$
on a bounded torsion group.

\lead{Level and frame.}
Hence these are triples in \cite[Definition~6.4]{O}. Each is a generator
in Definition~6.7 there, of relative dimension and cohomological degree
two, with the unit on a point as anchor. Include $\Q(1)$ separately.
Pass to a connected finite \'etale level cover trivializing the lattice
modulo $4$, as in \cite[\S6.2]{O}. For example, trivialize the reduction
of the matching dyadic lattice on the geometric base. The cover and a
lift of $x$ exist over $k$ and $K$, respectively, since $K$ is
algebraically closed. Retain the notation $S,x$. Choose an interior
sector with a flat lattice marking and a de~Rham frame algebraic over
$k$. In an interior chart one can choose a small coordinate polydisk
containing $x$ with algebraic center and radii and a slightly larger
chart for continuation. We use the closed affine frame coordinates of
\cite[\S7.6]{O}, including the inverse matrices. No morphism defining
$M$ as a subquotient has been spread.

\section{From finite precision to the original point}\label{sec:point}

Here we give the pointwise step of \cite[Proposition~2.1]{LL}, to make
explicit the passage from the assumed theorem to an ordinary complex
point. Write $B$ for the marked rational Betti space of the joint
system, $c(y)$ for its horizontal comparison, and $\sigma$ for the
independent tuple of invertible frame matrices. Use block matrices on
$B$. Set
\[
 p=(x,c(x)),\qquad \Phi(y,\sigma)=c(y)^{-1}\sigma,\qquad
 \Omega=\Phi^{-1}d\Phi=\sigma^{-1}\nabla\sigma .
\]
The last expression is algebraic over $k$. Let $W$ be a smooth
$k$-open of the irreducible $k$-Zariski locus of $p$ containing $p$.
It exists by genericity in characteristic zero. Put
$E=\Omega_p(T_pW_{\C})\subseteq\End(B_{\C})$.
Write $M_a$ for the rational Mumford--Tate group at the base of a
marked point $a$, and $\frmm_a=\Lie(M_a)_{\C}$.

\begin{prop}[Pointwise lower inclusion]\label{prop:point}
Under the comparison hypothesis of Theorem~\ref{thm:main},
$\frmm_p\subseteq E$.
\end{prop}

\begin{proof}
The algebraic matrix of $\Omega|_{TW}$ in local $k$-bases has maximal
rank at $p$ by genericity. It has constant rank near $p$, equal to
the rank of $d(\Phi|_W)$. In a single holomorphic constant-rank chart
let $L$ be the local fiber of $\Phi|_W$ over $1$. The image germ is
smooth there and has the same tangent space at $1$ for every preimage
in this chart. Thus
\begin{equation}\label{eq:leaf}
       \Omega_a(T_a W_\C)=E\qquad(a\in L).
\end{equation}

\lead{Approximation on the graph.}
Work in a countably saturated ultrapower over the positive integers
as in \cite[\S7.1]{O}, writing $ {}^*$ when necessary to distinguish
internal objects. Use a positive infinite scale $u$ and $g=0$. A
subpower quantity is bounded by $u^\epsilon$ for every positive
standard rational $\epsilon$. A low polynomial list has subpower
length, degrees, logarithmic heights and degree of a single common
number field for its coefficients. Every fixed finite list over $k$
is low. A scalar is moderate when $\log^+$ of its absolute value is
subpower, and negligible when zero or its inverse is not moderate.
Residues are modulo negligible elements. Gap means that low
polynomials with negligible value vanish exactly.

Regard $p$ as a constant moderate tuple. Let $Y_0$ and $X_0$ be its
residue low locus and that of its base. By
\href{\ZP/build/main.tex\#L2852-L2861}{Theorem~7.6(ii)} of \cite{O}
there is a representative $a$ of the residue of $p$ with gap
\emph{on the comparison graph}, in the continued marking. Its
displacement from $p$ is infinitesimal. The equations of the closed
$k$-locus of $p$ vanish at $a$ by gap, since evaluation respects
residues. By \cite[Lemmas~7.3 and 7.5]{O}, $Y_0$ is the exact low
locus of $a$, so these same equations hold on $Y_0$. The open
conditions for $W$ persist. Hence $Y_0\subseteq{}^*W$ locally,
and $a\in{}^*L$.

The base subtuple inherits gap. It is smooth on $X_0$ by exact
low genericity and the low description of the smooth open
\cite[Lemmas~7.2--7.3]{O}. Write $a=[a_i]$ and similarly for the
loci. On a marked smooth locus a fiber group is contained in the
generic group $M_{X_0}$, componentwise in this ultrapower
\cite[\S6.1]{O}. Indeed in a flat marking there are countably many rational
tensors. Their Hodge loci are closed analytic. At a very general
point only conditions holding on the whole branch occur. With the
Tate line included these tensors cut out the generic group. The assumed submersion and \eqref{eq:leaf} yield
\[
 [\frmm_{a_i}]\ \subseteq\ \Lie(M_{X_0})_{{}^*\C}
 ={}^*\Omega_a(T_aY_0)\ \subseteq\
 {}^*\Omega_a(T_a{}^*W)={}^{*}E .
\]
For every fixed neighborhood of $p$ the indices with $a_i$ in
that neighborhood, on $L$, and $\frmm_{a_i}\subseteq E$ form a
set in the ultrafilter. We have proved the ordinary closure statement
\begin{equation}\label{eq:closure}
     p\in\ol{\{b\in L:\frmm_b\subseteq E\}}^{\,\mathrm{an}} .
\end{equation}
Only internal conditions in the displayed inclusion are read
componentwise. No transfer of the external gap predicate is used.

\lead{The rational directions form a Lie algebra.}
Set $R=E\cap\End_{\Q}(B)$. For $u_1\in R$, solve
$\Omega(X_1)=u_1$ at the generic point of $W$ over $k(W)$.
Indeed $p$ embeds that field into $\C$, and solvability of a linear
system descends by equality of the ordinary and augmented ranks.
Thus $X_1$ is a rational vector field with this constant evaluation.
It is regular at $p$, which belongs to every nonempty $k$-open.
Obtain $X_2$ similarly for $u_2$. The Maurer--Cartan identity gives
\[
 -\Omega([X_1,X_2])=d\Omega(X_1,X_2)=-[u_1,u_2].
\]
Evaluation at $p$ shows $[u_1,u_2]\in R$. We use no bracket
closure assertion for all of $E$.

\lead{A single algebraic group.}
Among connected rational algebraic subgroups of $\GL(B)$ with Lie
algebra contained in $R$, choose one of maximal dimension, $H$.
Every candidate normalizes $R$. Indeed the Lie algebra of the
stabilizer of $R$ under conjugation contains $R$, since $R$ is a Lie
algebra. Intersect a candidate with that stabilizer. The scheme
intersection has the same Lie algebra as the candidate, so in
characteristic zero it has the same dimension. Connectedness forces
equality.

For any other candidate $J$, the closures of $(HJ)^d$ are nested
geometrically irreducible varieties over $\Q$. Their dimensions
stabilize, so their common eventual value $P$ is the closure of
the group generated by $H$ and $J$. Some product map
$(H\times J)^d\to P$ is dominant. In characteristic zero its
differential is surjective at a general point. Right translation
identifies that differential with
\[
   (\delta b)b^{-1}=\sum_{i=1}^{2d}
    \Ad(b_1\cdots b_{i-1})\big((\delta b_i)b_i^{-1}\big),
       \qquad b=b_1\cdots b_{2d}.
\]
Every term belongs to $R_\C$ by normalization. It follows that
$\Lie(P)\subseteq R$ by scalar descent. Thus $P=H$ by maximality
and $J\subseteq H$. In particular $\Lie(H)_\C\subseteq E$.
This argument does not require $R$ itself to be algebraic.

\lead{Returning to the point.}
All groups $M_b$ in \eqref{eq:closure} satisfying the inclusion
are connected and rational \cite[Lemma~6.1]{O}, hence contained
in $H$. By Chevalley's theorem \cite[Theorem~4.27]{Milne}, $H$ is
the stabilizer of a rational line $\ell$ in a finite-dimensional
representation of $\GL(B)$. Embed that representation into a finite
sum of mixed tensor powers of $B$ by tensor generation and complete
reducibility \cite[Proposition~2.20]{DM}.

At each of the indicated $b$, $\ell$ is a sub-mixed Hodge structure
by Tannakian duality. The least $w$ for which $\ell\subset W_w$
in the tensor construction is constant by flatness of the weight
filtration. At any of those points a rational line is pure of type
$(r,r)$, so $w=2r$. The closed condition $\ell_\C\subset F^r$ holds
at $p$ by \eqref{eq:closure} and continuity. A nonzero rational
generator now defines a morphism from $\Q(-r)$ at $p$, preserving
both filtrations. Strictness \cite[Theorem~2.3.5]{DH} makes its
image a substructure. Thus $M_p\subseteq H$, proving
$\frmm_p\subseteq\Lie(H)_\C\subseteq E$.
\end{proof}
\newpage
\section{Proof and a relative form}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:base} we can assume $K$ algebraically closed.
Take $V$ from Lemma~\ref{lem:gen} for $M$. Apply
\S\ref{sec:family} to its curves. At the selected fiber
Lemma~\ref{lem:surface} gives a rational isomorphism on the Hodge
side and an isomorphism over $K$ on the de~Rham side, commuting
with comparison. Thus the marked point group $M_p$ is conjugate to
$\MT(V)$ and $K(c(x))=K(P_V)$. All base coordinates, including
the level lift, are in $K$ and matrix inversion is rational. Hence
$k(p)\subseteq K(P_V)$.

Since $p$ is $k$-generic in $W$, Proposition~\ref{prop:point} gives
\[
\begin{aligned}
 \trdeg_{\Q}K(P_V)&\ \ge\ \trdeg_k k(p)
       =\dim W=\dim_{\C}T_pW_\C\\
 &\ \ge\ \dim_\C E\ \ge\ \dim M_p
       =\dim\MT(V)=\dim G_K(V).
\end{aligned}
\]
The last equality uses Andr\'e on $V$, which was defined as an object
generated by $1$-motives. No assertion about motivic Galois groups of
arbitrary surfaces is used. Now Lemma~\ref{lem:torsor} proves the
required bound for $M$.

Returning to the original $K$, if $K/\Q$ is algebraic then
Lemma~\ref{lem:torsor} bounds the same transcendence degree from above.
The point has full transcendence degree over $K$ and hence is generic
by Lemma~\ref{lem:integral}.
\end{proof}

\begin{cor}[Adjoining fixed periods]\label{cor:rel}
For $k\subseteq K$, $M\in\mathcal C_1(K)$ and
$N\in\mathcal C_1(k)$ put $F_N=k(P_N)$. Then
\begin{equation}\label{eq:relative}
 \trdeg_{F_N} F_N K(P_M)
 \ \ge\
 \dim\ker\big(\MT(M\oplus N_K)\longrightarrow\MT(N)\big).
\end{equation}
\end{cor}
\begin{proof}
Apply the theorem to $M\oplus N_K$ and use equality for $N/k$.
The projection to $\MT(N)$ is surjective by Tannakian duality.
If the left side is infinite the inequality is automatic.
\end{proof}

\lead{What equality means.}
For algebraic $K$, the ideal of polynomial relations over $K$
among the entries, after inverting the determinant, is the defining
ideal of the period torsor in the invertible matrix space.
This is the genericity formulation in \cite[letter, pp.~24--25]{Letter}. This statement uses rational
Nori motives. It does not assert that all Hodge classes are algebraic
cycles. The point need not be generic over a transcendental field $K$.

\lead{Schanuel's inequality.}
We recover \cite[Theorem~1.1]{Sch} by the Kummer specialization
of \cite[Corollaire~1.3]{B02}. Take $\Q$-linearly independent $z_1,\ldots,z_n$, put $a_i=e^{z_i}$
and $T=2\pi i$, and use $[\Z^n\to\G_m]$ with images $a_i$ over
$K=k(a_1,\ldots,a_n)$. Its period field over $K$ is $K(T,z_1,\ldots,z_n)$
by integration of $dx/x$. On the graded pieces the group has dimension
one. Its translation kernel has dimension
$m=\dim_\Q\langle z_i\bmod T\Q\rangle$. Indeed a rational row $(b_i)$ kills
the translations exactly when the corresponding extension splits,
since the remaining group is reductive. After clearing denominators
this is equivalent to $\prod a_i^{b_i}$ being torsion, by Hodge full
faithfulness for $1$-motives \cite[Proposition~2.0.1]{Andre}.
Thus the bound gives $1+m$. If $T$ belongs to the span, $m=n-1$
and $T$ is already present. Otherwise $m=n$ and discarding $T$ costs
at most one. In either case $\trdeg_\Q K(z_1,\ldots,z_n)\ge n$.
\newpage
\subsection{A second proof over algebraic fields}\label{sub:fixed}

There is a shorter argument for all the fixed-period assertions in
this paper. It uses two other written results of OpenAI. We spell
out the deduction since the distinction between algebraic and
transcendental fields of definition affects the choice of input.

\begin{prop}\label{prop:orbit}
Assume OpenAI's period orbit bound
\cite[Theorem~7.3]{Orbit} and its Mumford--Tate theorem for
$1$-motives over number fields \cite[Theorem~1.2]{OMT} at the
prime $2$. Then the conclusions of Theorem~\ref{thm:main} hold
whenever $K/\Q$ is algebraic.
\end{prop}
\begin{proof}
By Lemmas~\ref{lem:base} and~\ref{lem:integral} it suffices to prove
the transcendence-degree equality over $k=\ol{\Q}$.
In Lemma~\ref{lem:gen} choose the pairs needed for $M$. The curves,
the points and their completions are defined over a common number
field $F\subset k$, after a finite extension if necessary. Over $F$
form the direct sum of $1$-motives
\[
           P=\Q(1)\oplus\bigoplus_i A(C_i,D_i).
\]
Let $V=(P_k)^*$. Replacing the Tate summand in Lemma~\ref{lem:gen}
by its dual does not change the generated category, so
$M\in\ttg{V}$.

The realization of $P^*$ is
\[
      U=\Q(-1)\oplus\bigoplus_i H^1(C_i,D_i;\Q)
\]
in Betti, de~Rham and arithmetic $2$-adic coordinates by
\cite[Proposition~5.5, Lemma~5.7 and Corollary~5.9]{AB}.
This system is compatibly presented in the sense of \cite[\S8.1]{Orbit}.
Indeed each $C_i$ is smooth quasi-projective and each nonempty
$D_i$ is a smooth divisor, possibly disconnected. For $D_i$ empty
one takes absolute cohomology. There are no subquotient maps to
verify in this presentation.

Write $G_2(U)$ for the connected algebraic monodromy group of the
arithmetic $2$-adic realization. The orbit bound gives
\[
          \trdeg_k k(P_V)\ \ge\ \dim G_2(U).
\]
It applies to the inverse comparison matrix, with the same entry
field. Dualizing a representation carries its algebraic image
isomorphically to the contragredient image. Thus by
\cite[Theorem~1.2]{OMT},
\[
       \dim G_2(U)=\dim G_2(P)=\dim\MT(P)=\dim\MT(V).
\]
Use Lemmas~\ref{lem:base} and~\ref{lem:torsor} to pass from $V$
to $M$ and obtain equality. Genericity follows as before.
\end{proof}

\noindent Accordingly, the results in \S\S\ref{sec:central}--\ref{sec:integral}
follow under either set of hypotheses. For a transcendental base the
number field $F$ used here need not exist. This is where the passage
to a family in \S\ref{sec:family} enters the general proof.

\lead{Comparison with the Lean statement.}
In \cite{Lean} the predicate \texttt{IsOneMotivic} is generated by
framed realizations over $\ol{\Q}$. The theorem
\texttt{IndividualPeriods.assembled} gives the quoted conclusion for
these systems. We cite it to identify the overlap. The proof above
uses the written orbit bound and the arithmetic comparison at $2$.
The identification of the motivic group and the treatment of
components over $K$ are supplied by Lemmas~\ref{lem:base}
and~\ref{lem:integral}.
\newpage
\section{Independent descent by derivations}\label{sec:alternate}

This proof of the lower bound uses compatible flags only at the
chosen fiber. It applies even when one knows a Hodge realization
with compatible $K$-de~Rham flags without knowing a motivic
description of the large system. Assume $K$ algebraically closed
and $\trdeg_\Q K<\infty$. Write $P=c(x)$ and
$\frg=\Lie\MT(B)_\C$. Suppose a rational mixed Hodge structure $U$
is a subquotient of a mixed tensor construction $\T(B)$, with
corresponding flags over $K$ on the de~Rham side, compatible with
comparison. Write $M_0$ for its comparison matrix. We claim that
\[
 \trdeg_k K(M_0)\ \ge\ \dim \MT(U).
\]

\lead{Lifting directions.}
The group map $\MT(B)\to\MT(U)$ is faithfully flat by
\cite[Proposition~2.21]{DM}. Its differential
$\rho:\frg\to\frh=\Lie\MT(U)_\C$ is onto by characteristic zero.
At the generic point $p$, $T_pW_\C$ identifies with
$\Der_k(k(p),\C)$ by localization of differentials. Every such
derivation extends to $\C$ by choosing values on a transcendence
basis and extending uniquely across the separable algebraic part.
In affine base coordinates $x_i$ write the connection matrix locally
as $\sum_i\Gamma_i\,dx_i$. On $\Der_k(\C,\C)$ put
\[
 \omega(d)=P^{-1}\left(dP+\Big(\sum_i\Gamma_i(x)\,d x_i\Big)P\right).
\]
By Proposition~\ref{prop:point}, $\frg\subseteq\operatorname{im}\omega$.
On the vector subspace $\D=\omega^{-1}(\frg)$, the map
$\rho\circ\omega:\D\to\frh$ is surjective.

\lead{Only test derivations killing $K$.}
If $d\in\D$ kills $K$, then $dP=P\,a$ with $a=\omega(d)$.
Put $C=\T(P)$. The product rule gives $dC=C\,A$ where $A$ is the
induced infinitesimal action of $a$. On a dual factor the action is
$-a^{\mathsf t}$, as follows by differentiating the inverse transpose.
Let $I$ include the Betti subspace, $L$ project it onto $U$, and $Q$
extend the de~Rham quotient map to the whole tensor space over $K$.
For the restricted action $B_0$ the identities are
\[
      QCI=M_0L,\qquad AI=IB_0,\qquad LB_0=\rho(a)L .
\]
The first map $Q$ need have no Hodge or horizontal compatibility
outside the subspace. Since $d$ kills the entries of $Q,I,L$,
\[
 (dM_0)L=QCAI=QCIB_0=M_0LB_0=M_0\rho(a)L .
\]
Cancel the surjection $L$. Thus $dM_0=M_0\rho(a)$.

\lead{The dimension count.}
Every $d\in\D$ killing $K(M_0)$ lies in the kernel of
$\rho\circ\omega$ by invertibility of $M_0$. This surjection
therefore factors through the \emph{image} of restriction to
$\Der_k(K(M_0),\C)$. The latter space has dimension
$\trdeg_k K(M_0)$, proving the claim. There is no assertion about
$dQ$ for derivations moving $K$. For a single $1$-motive one may
apply this argument to its tensor dual, using Lemma~\ref{lem:gen}
before taking tensor constructions. The dual recovers the same
period field and the same group dimension.
\newpage
\section{A relative consequence for nonsplit extensions}\label{sec:central}

We now need only the algebraic-base case of Theorem~\ref{thm:main},
under either comparison hypothesis as explained in
\S\ref{sub:fixed}. All objects in this section are over $k=\ol{\Q}$. Write $G_M=\MT(M)$,
$U_M=R_uG_M$ for the unipotent radical and $D_M=[U_M,U_M]$ for its
algebraic commutator subgroup. Define two fields, in both cases using
$N\in\mathcal C_1(k)$,
\[
 F_{\mathrm p}=k\big(P_N: U_N=1\big),\qquad
 F_{\mathrm c}=k\big(P_N: U_N\ \text{commutative}\big).
\]
The first contains all pure abelian periods and, by
\cite[Corollary~1.3.1]{Andre}, is generated by periods of objects of
abelian type in the semisimple category. The second includes
$F_{\mathrm p}$, all logarithms of nonzero
algebraic numbers and all periods of $1$-motives with at most two
nonzero weight grades. In the last case the kernel of the action on
the graded object is a subgroup of a vector group, and the graded
group is reductive by polarizability.

\begin{theorem}\label{thm:central}
For each $M\in\mathcal C_1(k)$ one has
\[
 \boxed{\displaystyle
 \trdeg_{F_{\mathrm p}} F_{\mathrm p}(P_M)=\dim U_M,
 \qquad
 \trdeg_{F_{\mathrm c}} F_{\mathrm c}(P_M)=\dim D_M .}
\]
Each equality holds also after taking the algebraic closure of its
coefficient field in $\C$.
\end{theorem}
\begin{proof}
For a surjection of the connected groups in question the unipotent
radical maps onto the unipotent radical. Indeed the image is
unipotent and normal, and dividing by it gives a quotient of a
reductive group, hence a reductive group in characteristic zero.
Commutator subgroups therefore map onto commutator subgroups.
We use the usual algebraic derived group \cite[\S6, \S14]{Milne}.

A finite direct sum of objects with commutative radicals again has
commutative radical. The joint group embeds in the product of the
groups and projects onto each. Thus $F_{\mathrm c}$ is a directed
union of fields $F_N$ of Corollary~\ref{cor:rel}. For such $N$,
$D_{M\oplus N}$ projects onto $D_M$ and acts trivially on $N$.
The joint kernel in \eqref{eq:relative} therefore has dimension at
least $\dim D_M$. This lower bound survives the directed union. In
fact, a drop in transcendence degree of the finite tuple $P_M$
would make every subtuple of the required size dependent, witnessed
by finitely many equations over a single $F_N$.

Conversely, $D_M$ is characteristic in $U_M$, hence normal in $G_M$.
Take a faithful finite-dimensional representation of $G_M/D_M$ and
pull it back to $G_M$. By Tannakian duality and Andr\'e it defines an
object $N_0\in\ttg{M}$ with group $G_M/D_M$. Its unipotent radical is
$U_M/D_M$, so $k(P_{N_0})\subseteq F_{\mathrm c}$.
Lemma~\ref{lem:torsor} applied to $M,N_0$ bounds the relative
transcendence degree above by $\dim D_M$. For the first equality, use
the same proof with $U$ in place of $D$ throughout, and trivial
radicals in place of commutative ones. In particular, the upper
bound uses a faithful representation of $G_M/U_M$. Algebraic base
extension preserves both relative transcendence degrees.
\end{proof}

\lead{Interpretation.}
The difference of these two counts measures the contribution of the
abelianization of the radical. An independent logarithm can also appear in the
weight $-2$ block. That observation alone does not put it in the
commutator subgroup. For a Kummer motive the whole unipotent
radical is commutative, so the degree of transcendence over
$F_{\mathrm c}$ is zero.
\newpage
\subsection{A rectangular block of independent periods}\label{sub:rectangle}

Let $A/k$ be a simple abelian variety of dimension $g>0$ with
polarization $\lambda:A\to A^\vee$, and let
$D=\End(A)\otimes_\Z\Q$. Choose $r,s\ge1$ and
\[
 P_1,\ldots,P_r,\ Q_1,\ldots,Q_s\in A(k)
\]
jointly independent in the left $D$-space $A(k)\otimes_\Z\Q$.
Let $G$ be the extension of $A$ by $\G_m^s$ with classes
$\lambda(Q_j)$ in $A^\vee(k)$ and let
$M=[\Z^r\to G]$ send the basis vectors to arbitrary algebraic lifts
of the $P_i$. These are the usual extension parameters of Cartier
duality \cite[\S10.2.10--12]{DH3}. Take Betti and de~Rham bases
adapted to the weight filtration, putting the weights in the order
$-2,-1,0$. Write the comparison as
\[
 P_M=\begin{pmatrix}
        T & B & C\\
        0 & P_A & X\\
        0 & 0 & L
      \end{pmatrix},\qquad C\in\operatorname{Mat}_{s\times r}(\C).
\]
Here $T,L$ denote the Tate and lattice blocks.

\begin{cor}\label{cor:rectangle}
All $2g(r+s)+rs$ entries of $B,X,C$ together are algebraically
independent over $\ol{F_{\mathrm p}}$. The $rs$ entries of $C$ remain
algebraically independent over $\ol{F_{\mathrm c}}$. In particular for $r=s=1$ the remaining
central entry is transcendental even after adjoining all the above
two-weight period fields.
\end{cor}
\begin{proof}
The smallest abelian subvariety of $A^r\times(A^\vee)^s$ containing
a positive multiple of the parameter tuple is the full product.
Otherwise, after the isogeny identification via $\lambda$, a nonzero
row of rational endomorphisms would annihilate the tuple modulo
torsion, by complete reducibility up to isogeny
\cite[Proposition~12.1]{AV}. This contradicts
the hypothesis. Thus Bertolin--Philippon's maximal case
\cite[\S3.1, Corollary~4.6 and the dimension formula on p.~2]{BP}
gives
$\dim U_M=2g(r+s)+rs$.

The radical acts trivially on all three pure grades.
Consequently its Lie algebra embeds into the strictly upper block
triangular matrices of sizes $s,2g,r$, whose dimension is exactly
$2g(r+s)+rs$. It is therefore that entire space. In this algebra
the only possible nonzero block of a bracket is the top right.
It is $b a'-b'a$ for adjacent blocks $b,b'$ of size $s\times 2g$
and $a,a'$ of size $2g\times r$. Choosing single matrix units
through one intermediate coordinate gives every $s\times r$ matrix
unit. Equivalently the group commutator of these adjacent elementary
unipotents has just that central entry. Hence $\dim D_M=rs$.

The diagonal blocks belong to $F_{\mathrm p}$. The other blocks
have $2g(r+s)+rs$ entries, so the first equality of
Theorem~\ref{thm:central} proves the first assertion.
All blocks other than $C$ belong to $F_{\mathrm c}$ by using the
subobject $W_{-1}M$ and the quotient $M/W_{-2}M$. Each has only two
weight grades. Theorem~\ref{thm:central} now gives $rs$ for the relative
degree of a tuple of length $rs$, as claimed.
\end{proof}

\lead{Boundary of the calculation.}
The independence hypothesis rules out repeated, torsion and
Cartier-related parameters. When it fails, the bracket image can
shrink. Theorem~\ref{thm:central} still applies with the actual
commutator subgroup.

\lead{Independence of choices.}
A different lift of a given Betti lattice vector changes its
comparison column by a rational combination of columns from
$W_{-1}M$. Their entries are in $F_{\mathrm c}$. Changing de~Rham
rows with fixed restriction to $W_{-2}M$ adds rows from the
two-grade quotient, again with entries in this field. Invertible
basis changes on the outer grades act on $C$ from the left and
right over $k$. These operations preserve the asserted algebraic
independence.
\newpage
\section{An explicit family of real elliptic integrals}\label{sec:integral}

Let $f(x)=x^3-x+1$ and $E:y^2=f(x)$ with origin $O$.
For integers $a>b\ge2$ set
\[
 I(a,b)=\int_a^\infty \frac{dx}{(x-b)\sqrt{x^3-x+1}}
\]
using the positive real square root. The integrand is regular along
the integration interval and is $O(x^{-5/2})$ at infinity.

Set $n_0=2$. Inductively let $n_{m+1}$ be the least integer
$n>n_m$ satisfying
\[
 n\equiv 2\pmod 8,\qquad
 \gcd\left(f(n),\,\prod_{\nu=0}^m f(n_\nu)\right)=1.
\]
The product is odd. A sufficiently large multiple of it congruent to
$2$ modulo $8$ exists and has $f(n)$ congruent to $1$ modulo the
product. Thus the sequence is infinite. It starts
$2,10,18,26,34,42,50,66,74,90,\ldots$.
Separate the endpoints and poles by setting
\[
 \mathcal A=\{3\}\cup\{n_{2i+1}:i\ge0\},\qquad
 \mathcal B=\{n_{2j}:j\ge0\}.
\]

\begin{cor}\label{cor:integral}
Under the hypotheses of Theorem~\ref{thm:main} or
Proposition~\ref{prop:orbit}, the indexed family
\[
       \big(I(a,b)\big)_{a\in\mathcal A,\ b\in\mathcal B,\ a>b}
\]
is algebraically independent over $\ol{F_{\mathrm c}}$.
It contains $I(3,2), I(10,2), I(26,2)$ and $I(26,18)$.
\end{cor}

\begin{proof}
Write $R_t=(t,\sqrt{f(t)})$. We first verify independence of these
algebraic points over $\End^0(E)=\End(E)\otimes_\Z\Q$.

\lead{Nontorsion.}
The curve has discriminant $-368$. For $R_3=(3,5)$, the
duplication formula gives $x(2R_3)=19/25$. For $n=n_i$ put
$d=f(n)$. The point $R_n$ corresponds under the quadratic twist to
the rational point $(dn,d^2)$ on
\[
      Y^2=X^3-d^2X+d^3 .
\]
Doubling there gives $X=(3n^2-1)^2/4-2dn$, a noninteger since $n$
is even. By Nagell--Lutz \cite[Theorem~1.1]{NL}, all these points
have infinite order.

\lead{Independence.}
The positive integers $f(n_i)$ are pairwise coprime and congruent
to $7$ modulo $8$, hence nonsquares with independent square classes.
In any finite subfamily, flipping one radical while fixing the others
negates precisely its point and fixes $R_3$. Subtraction rules out a
rational dependence modulo torsion.

All points are real. If a relation over $\End^0(E)$ existed in
$E(k)\otimes_\Z\Q$, divide by one nonzero coefficient to make it $1$
and add the complex conjugate relation. Every coefficient $c+\bar c$
is rational, since it is the trace on the rational period lattice
of the complex multiplier $c$. The normalized coefficient becomes $2$,
contradicting rational independence.
\newpage
\lead{The extension classes.}
Fix a finite nonempty list of index pairs. Use all its distinct
$a$'s and $b$'s, of counts $r$ and $s$, respectively. For each $b$ let
\[
     U_b=E\setminus\{R_b,-R_b\},\qquad
     D_0=\{O\}\cup\{R_a:\ a\text{ selected}\}.
\]
The generalized Jacobian $J_b$ of $U_b$ is an extension of $E$ by
$\G_m$. Its class, via the principal polarization of $E$, is
$\pm 2R_b$, by the boundary divisor $[R_b]-[-R_b]$
\cite[\S4.5, Lemma~4.24]{HW}. The possible sign reflects the choice
of generator of the torus character group. The $1$-motive
$M_b=A(U_b,D_0)$ has lattice basis the divisors $[R_a]-[O]$,
with images in $J_b$ projecting to $R_a$.

Form $G=\prod_{b,E} J_b$, the fiber product over $E$.
It is an extension of $E$ by $\G_m^s$. The lifts of each $R_a$
in the factors define a single lift in $G$. This gives a $1$-motive
$M=[\Z^r\to G]$ projecting to every $M_b$ by the identity on
lattices. The independence just proved applies also after doubling
the pole points. Corollary~\ref{cor:rectangle} therefore applies
to the full $s\times r$ block, including unused index pairs.

\lead{The entries.}
On $U_b$ use the algebraic differential
\[
                  \eta_b=\frac{\sqrt{f(b)}\,dx}{(x-b)y}.
\]
It has residues $1,-1$ at $R_b,-R_b$ and is regular elsewhere,
including at $O$. The pair $(\eta_b,0)$ gives a class in
$H^1_{\dR}(U_b,D_0)$. By the comparison in \S\ref{sec:curves}
and \cite[Lemma~12.9 and its proof]{HW} it gives a row of the
comparison for $M_b$. Its period about a small positive loop at
$R_b$ is $2\pi i$. Pull these rows back along $M\to M_b$.
Their restrictions to the torus part are independent, one on each
factor, so they can be completed to a weight-adapted de~Rham dual
basis. Choose rational Betti lifts of the lattice basis in $M$.

In $M_b$ a projected Betti lift for $a$ differs from any path from
$O$ to $R_a$ in $U_b$ by an absolute rational cycle. The period of
that cycle belongs to $F_{\mathrm c}$, since $H_1(U_b)$ has only
two weights. When $a>b$ use the path on the positive branch from
infinity down to $a$. The central entry is thus
\[
                  C_{b,a}=-\sqrt{f(b)}\,I(a,b)+c_{b,a},
                     \qquad c_{b,a}\in F_{\mathrm c}.
\]
No common path avoiding every puncture is required. A subtuple of
an independent tuple stays independent, as does its image under
these coordinatewise invertible affine changes. This proves the
corollary for the chosen finite list, hence for the family.
\end{proof}

\lead{A numerical check.}
With $x=3/u^2$, the integral $I(3,2)$ becomes
\[
 \frac{2}{3\sqrt3}\int_0^1
 \frac{u^2\,du}{(1-2u^2/3)\sqrt{1-u^4/9+u^6/27}}.
\]
The two series parameters lie in $[0,2/3]$ and $[0,2/27]$.
Truncating the geometric and binomial series at $320$ and $54$
terms gives the digits displayed in the introduction by positive geometric
tail bounds. The proof of independence uses no numerical estimate.
\newpage
\paragraph{Provenance and verification.}
OpenAI Codex was used extensively to develop the mathematical
arguments, write the manuscript, audit the deductions and check the
references. Lean~4 and Mathlib were used to check selected
linear algebra, derivation, field and commutator arguments.
Exact rational arithmetic bounds the example in
\S\ref{sec:integral}, with a separate SageMath check. These checks
cover parts of the written proofs. They do not verify the external
comparison results or certify the full deduction. All references to
the OpenAI release use the sources at revision \texttt{0a7d702ba75d}
of the \href{\OAI/CONTENTS.md\#family-382}{OpenAI mathematics repository}.

\end{document}